\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Disproof of the Farnan-Kenter conjecture on extremal PageRank distance},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\PR}{\mathbf{R}}
\newcommand{\normtwo}[1]{\lVert #1 \rVert_2}

\title{Disproof of the Farnan--Kenter conjecture on extremal PageRank distance}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Farnan and Kenter (\texttt{arXiv:2104.07727v1}, Theorem~2.1) constructed a family of ladder digraphs $\Gamma(k)$ on $k + 3$ vertices whose PageRank vectors at jumping parameters $\alpha_1 = 1$ and $\alpha_2 = 1 - 1/k$ satisfy $\lim_{k \to \infty} \normtwo{\pi_1 - \pi_{1 - 1/k}} = \sqrt{67/50}$, and conjectured (Conjecture~2.2) that $\normtwo{\pi_{\alpha_1} - \pi_{\alpha_2}} < \sqrt{67/50}$ holds for every finite unweighted directed graph and every pair of admissible jumping parameters $\alpha_1, \alpha_2 \in [0, 1]$. We disprove this conjecture. Deleting a single self-loop from the core of $\Gamma(k)$ yields an asymmetric digraph family $D_k$ on $k + 3$ vertices whose PageRank vectors are well defined at $\alpha_1 = 1$ and for all $\alpha \in [0, 1)$. Solving the stationary equations in closed form shows that $\lim_{k \to \infty} \normtwo{\pi_1 - \pi_{1 - 1/k}}^2 = 43/32 = 1.34375 > 67/50 = 1.34$, and an explicit elementary bound establishes $\normtwo{\pi_1 - \pi_{1999/2000}} > \sqrt{67/50}$ at $k = 2000$ ($n = 2003$ vertices). Exact rational arithmetic further locates the threshold along $\alpha_2 = 1 - 1/k$ at $k = 1302$ ($n = 1305$) and at $k = 1072$ ($n = 1075$) for $\alpha_2 = 1 - 10^{-6}$. The entire disproof---including the unichain theory, closed-form stationary vector, asymptotic limit $43/32$, explicit $k = 2000$ counterexample, and negation of the open predicate \lean{FarnanKenterConjecture} from Google DeepMind's \texttt{formal-papers-2021}---is formalized in Lean~4 (v4.36.0) under standard axioms only.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $D = (V, E)$ be a nonempty finite unweighted directed graph on $n = |V| \ge 1$ vertices (allowing loops and bidirected arcs, without parallel arcs), and let $d^+(j) := |\{i \in V : (j, i) \in E\}|$ denote the out-degree of $j \in V$. For a jumping (damping) parameter $\alpha \in [0, 1]$, the column-stochastic PageRank transition matrix~\cite{pagerank,langville2011google,gleich2015} $\PR(D, \alpha) \in \R^{V \times V}$ has entries
\begin{equation}\label{eq:pr-matrix}
  \PR(D, \alpha)_{ij} :=
  \begin{cases}
    \mathbf{1}[(j, i) \in E]\,\dfrac{\alpha}{d^+(j)} + \dfrac{1 - \alpha}{n}, & \text{if } d^+(j) \ne 0, \\[8pt]
    \dfrac{1}{n}, & \text{if } d^+(j) = 0,
  \end{cases}
\end{equation}
where row index $i$ is the destination vertex and column index $j$ is the source vertex. (As recorded in~\cite{fp2021}, the displayed formula in Section~1.1 of~\cite{farnan2021} inadvertently omits the adjacency condition $(j, i) \in E$ in the first branch of~\eqref{eq:pr-matrix}; all proofs in~\cite{farnan2021} use the standard matrix~\eqref{eq:pr-matrix}.) A probability distribution $\pi \in \R_{\ge 0}^V$ ($\sum_{v \in V} \pi_v = 1$) is a \emph{PageRank vector} of $(D, \alpha)$ if $\PR(D, \alpha)\,\pi = \pi$, equivalently $\pi^T \PR(D, \alpha)^T = \pi^T$. Following standard Markov-chain theory~\cite{hornandjohnson} and the formalization~\cite{fp2021}, we call $(D, \alpha)$ \emph{PageRank-convergent} if the row-stochastic matrix $\PR(D, \alpha)^T$ is \emph{unichain} (possesses a unique closed communicating class $C \subseteq V$) and \emph{aperiodic} on $C$ (for every $x \in C$ there exists $N \in \N$ such that $((\PR(D, \alpha)^T)^m)_{xx} > 0$ for all $m \ge N$). Under this condition, $(D, \alpha)$ has a unique PageRank vector $\pi_\alpha = \pi_\alpha(D)$, and $\PR(D, \alpha)^t \to \pi_\alpha \mathbf{1}^T$ as $t \to \infty$. Whenever $0 \le \alpha < 1$, every entry of $\PR(D, \alpha)$ is strictly positive, so $(D, \alpha)$ is automatically PageRank-convergent.

While the functional dependence of $\pi_\alpha$ on $\alpha$ has been studied extensively~\cite{boldi2005,boldi2009,son2012,aksoy2016extreme}, Farnan and Kenter~\cite{farnan2021} posed the extremal problem of maximizing the Euclidean distance $\normtwo{\pi_{\alpha_1} - \pi_{\alpha_2}}$ over all finite directed graphs $D$ and all admissible pairs $\alpha_1, \alpha_2 \in [0, 1]$ (Problem~1.1 of~\cite{farnan2021}). Since any two probability distributions satisfy $\normtwo{\pi_{\alpha_1} - \pi_{\alpha_2}} \le \sqrt{2}$, the supremum lies in $[0, \sqrt{2}]$. In Theorem~2.1 of~\cite{farnan2021}, they constructed a $k + 3$-vertex ladder digraph $\Gamma(k)$ achieving
\[
  \lim_{k \to \infty} \normtwo{\pi_1(\Gamma(k)) - \pi_{1 - 1/k}(\Gamma(k))} = \sqrt{\frac{67}{50}} \approx 1.157584,
\]
and conjectured that this limit is a strict universal upper bound:

\medskip
\noindent\textbf{Conjecture~2.2 of~\cite{farnan2021} (\lean{FarnanKenterConjecture} in~\cite{fp2021}).}
\emph{For every nonempty finite unweighted directed graph $D$ (possibly with loops and bidirected arcs) and any two jumping parameters $\alpha_1, \alpha_2 \in [0, 1]$ for which $(D, \alpha_1)$ and $(D, \alpha_2)$ are PageRank-convergent,}
\[
  \normtwo{\pi_{\alpha_1}(D) - \pi_{\alpha_2}(D)} < \sqrt{\frac{67}{50}}.
\]
\medskip

Our main result refutes this conjecture via an explicit one-parameter family of digraphs $D_k$ on $k + 3$ vertices.

\begin{theorem}\label{thm:main}
For each integer $k \ge 1$, let $D_k$ be the unweighted directed graph on the $k + 3$ vertices $\{c_1, c_2, b_1, \dots, b_k, a\}$ with arc set
\begin{align*}
  c_1 &\to \{c_1, c_2, b_1\}, &
  c_2 &\to \{c_1\}, \\
  b_i &\to \{c_1, c_2, b_{i+1}\} \quad (1 \le i < k), &
  b_k &\to \{c_1, c_2, a\}, &
  a &\to \{a\}.
\end{align*}
Then:
\begin{enumerate}
  \item[(a)] For every $k \ge 1$, $(D_k, 1)$ is PageRank-convergent with unique PageRank vector $\pi_1(D_k) = e_a$ (mass $1$ at $a$ and $0$ elsewhere), and for every $\alpha \in [0, 1)$, $(D_k, \alpha)$ is PageRank-convergent with the explicit closed-form PageRank vector of Proposition~\ref{prop:closed}.
  \item[(b)] Along $\alpha_k := 1 - 1/k$,
  \begin{equation}\label{eq:limit}
    \lim_{k \to \infty} \normtwo{\pi_1(D_k) - \pi_{1 - 1/k}(D_k)}^2 = \frac{43}{32} = 1.34375 > \frac{67}{50} = 1.34,
  \end{equation}
  so $\lim_{k \to \infty} \normtwo{\pi_1(D_k) - \pi_{1 - 1/k}(D_k)} = \sqrt{43/32} \approx 1.159202 > \sqrt{67/50}$.
  \item[(c)] Explicitly, at $k = 2000$ ($n = 2003$ vertices), $\alpha_1 = 1$, and $\alpha_2 = 1999/2000$,
  \begin{equation}\label{eq:k2000}
    \normtwo{\pi_1(D_{2000}) - \pi_{1999/2000}(D_{2000})} > \sqrt{\frac{67}{50}}.
  \end{equation}
  Consequently, Conjecture~2.2 of~\cite{farnan2021} (\lean{FarnanKenterConjecture}) is false.
\end{enumerate}
\end{theorem}

\begin{remark}[Relation to $\Gamma(k)$ and the heuristic of Section~3 of~\cite{farnan2021}]\label{rem:mechanism}
In Farnan and Kenter's ladder graph $\Gamma(k)$ (Section~2.1 of~\cite{farnan2021}), the two core vertices have out-neighborhoods $C_1 \to \{C_1, C_2\}$ and $C_2 \to \{C_1, C_2, B_1\}$, while the chain $B_1, \dots, B_k$ and sink $A$ are identical to those of $D_k$. Deleting the \emph{single} self-loop $(C_1, C_1)$ in $\Gamma(k)$ and relabeling $C_1 \mapsto c_2$, $C_2 \mapsto c_1$ turns $\Gamma(k)$ into $D_k$. In $\Gamma(k)$, the symmetric core forces $\pi_{C_1} = \pi_{C_2} \to 2/5$, giving a limiting quasi-stationary distribution $(2/5, 2/5, \frac{2}{15} 3^{-(i-1)}, 0)$ whose squared $\ell_2$-norm is $2(2/5)^2 + \sum_{i \ge 1} (\frac{2}{15} 3^{-(i-1)})^2 = 8/25 + 1/50 = 17/50 = 0.34$. Removing the loop on $c_2$ breaks the core symmetry to $\pi_{c_1} = (1+\alpha)\pi_{c_2}$, shifting the limiting distribution to $(1/2, 1/4, \frac{1}{6} 3^{-(i-1)}, 0)$: the core squared norm decreases slightly from $8/25 = 0.32$ to $1/4 + 1/16 = 5/16 = 0.3125$, but concentrating mass on the exit vertex $c_1$ raises the chain squared norm from $1/50 = 0.02$ to $1/32 = 0.03125$, for a net gain of $11/32 - 17/50 = 3/800 = 0.00375$. The heuristic calculation in Section~3 of~\cite{farnan2021} maximized $1 + \frac{m^4 + 2m^3 + m}{(m+2)(m^2+1)^2}$ over $m$-vertex \emph{clone-symmetric} cores (which attains $4/3$ at $m=1$ and $67/50$ at $m=2$), and therefore did not include asymmetric cores such as $D_k$.
\end{remark}

\section{Exact PageRank vectors of \texorpdfstring{$D_k$}{D\_k}}\label{sec:exact}

Throughout, let $k \ge 1$ and $n = k + 3$. By definition of $D_k$, every vertex has positive out-degree:
\[
  d^+(c_1) = 3, \qquad d^+(c_2) = 1, \qquad d^+(b_i) = 3 \;\;(1 \le i \le k), \qquad d^+(a) = 1.
\]
(Notice that the edge set of $D_k$ has no parallel arcs and all out-neighbors are distinct for $k \ge 1$.)

\begin{proposition}[PageRank convergence and stationary vector at $\alpha = 1$]\label{prop:alpha1}
For every $k \ge 1$, $(D_k, 1)$ is PageRank-convergent and its unique PageRank vector is $\pi_1(D_k) = e_a$.
\end{proposition}

\begin{proof}
Let $P := \PR(D_k, 1)^T$. Since every vertex has positive out-degree, $P_{uv} = \mathbf{1}[(u, v) \in E(D_k)] / d^+(u)$, so $P$ is row-stochastic with $P_{aa} = 1$ and $P_{av} = 0$ for all $v \ne a$. Moreover, every vertex can reach $a$ in $D_k$ with positive probability: $a$ reaches $a$ in $0$ steps; $b_k$ reaches $a$ in $1$ step; by backward induction, $b_i$ reaches $a$ in $k - i + 1$ steps via $b_i \to b_{i+1} \to \dots \to b_k \to a$; $c_1$ reaches $a$ via $c_1 \to b_1$; and $c_2$ reaches $a$ via $c_2 \to c_1$.

Consequently, the communicating class of $a$ is $\{a\}$ itself (no state other than $a$ is reachable from $a$), and $\{a\}$ is closed. Conversely, any closed communicating class $C$ contains some vertex $x$, which can reach $a$ in finitely many steps, so $a \in C$; since $\{a\}$ is closed, $C = \{a\}$. Thus $P$ is unichain with unique closed communicating class $\{a\}$. Because $(P^m)_{aa} = 1 > 0$ for all $m \ge 1$, $P$ is aperiodic on $\{a\}$, proving that $(D_k, 1)$ is PageRank-convergent. Finally, $e_a$ is a probability distribution satisfying $\PR(D_k, 1)\,e_a = e_a$ (as $a$ has no outgoing arc to any $v \ne a$ and has the self-loop $(a, a)$ with $d^+(a) = 1$), so by unichain uniqueness $\pi_1(D_k) = e_a$.
\end{proof}

We now solve $\PR(D_k, \alpha)\,\pi = \pi$ explicitly for $0 \le \alpha < 1$. Set
\begin{equation}\label{eq:defs-aux}
\begin{aligned}
  \beta &:= \frac{1 - \alpha}{k + 3}, &
  r &:= \frac{\alpha}{3} \in \bigl[0, \tfrac{1}{3}\bigr), &
  v &:= \frac{\beta}{1 - r}, \\
  A &:= \frac{r(1 - r^k)}{1 - r}, &
  B &:= v(k - A), &
  \Delta &:= \frac{1}{1 + \alpha} - r(1 + A).
\end{aligned}
\end{equation}

\begin{proposition}[Closed-form PageRank vector for $0 \le \alpha < 1$]\label{prop:closed}
For every integer $k \ge 1$ and every $\alpha \in [0, 1)$, we have $\Delta > 0$, $(D_k, \alpha)$ is PageRank-convergent, and its unique PageRank vector $\pi_\alpha(D_k)$ is given by
\begin{equation}\label{eq:closed-sol}
\begin{aligned}
  \pi_\alpha(c_1) &= c_1^* := \frac{\beta + r B}{\Delta}, &
  \pi_\alpha(c_2) &= c_2^* := \frac{c_1^*}{1 + \alpha}, \\
  \pi_\alpha(b_i) &= b_i^* := (c_1^* - v)\,r^i + v \quad (1 \le i \le k), &
  \pi_\alpha(a) &= a^* := 1 - c_1^* - c_2^* - S^*,
\end{aligned}
\end{equation}
where $S^* := \sum_{i=1}^k b_i^* = A c_1^* + B$. Moreover, the squared $\ell_2$-distance from $e_a$ is
\begin{equation}\label{eq:FD}
  F_D(k, \alpha) := \normtwo{\pi_1(D_k) - \pi_\alpha(D_k)}^2 = (c_1^*)^2 + (c_2^*)^2 + Q_D(k, \alpha) + (1 - a^*)^2,
\end{equation}
where
\begin{equation}\label{eq:QD}
  Q_D(k, \alpha) := \sum_{i=1}^k (b_i^*)^2
  = (c_1^* - v)^2\,\frac{r^2(1 - r^{2k})}{1 - r^2} + 2(c_1^* - v)\,v\,A + k v^2.
\end{equation}
\end{proposition}

\begin{proof}
Since $0 \le \alpha < 1$, we have $0 \le r < 1/3$ and $1 - r > 0$. Thus $0 \le A \le r/(1 - r)$ and
\[
  r(1 + A) \le r\left(1 + \frac{r}{1 - r}\right) = \frac{r}{1 - r} = \frac{\alpha}{3 - \alpha} < \frac{1}{1 + \alpha},
\]
because $\alpha(1 + \alpha) - (3 - \alpha) = \alpha^2 + 2\alpha - 3 = (\alpha - 1)(\alpha + 3) < 0$. Hence $\Delta > 0$, and the formulas in~\eqref{eq:closed-sol} are well defined.

Because $0 \le \alpha < 1$, every entry of $\PR(D_k, \alpha)$ is at least $\beta > 0$, so $\PR(D_k, \alpha)^T$ is strictly positive, hence unichain and aperiodic; therefore $(D_k, \alpha)$ is PageRank-convergent with a unique PageRank vector $\pi_\alpha$. Furthermore, in any unichain Markov chain, any real vector $\pi^*$ with $\sum_v \pi^*(v) = 1$ and $\PR(D_k, \alpha)\,\pi^* = \pi^*$ must equal $\pi_\alpha$ (since $\pi^* - \pi_\alpha$ is a zero-sum fixed vector of a unichain stochastic matrix, hence $0$, which automatically implies $\pi^* \ge 0$).

Let $\pi^*$ be the vector defined by~\eqref{eq:closed-sol}, and write $b_0^* := c_1^*$. Summing the geometric series $\sum_{i=1}^k r^i = A$ gives
\[
  \sum_{i=1}^k b_i^* = (c_1^* - v)A + k v = A c_1^* + v(k - A) = A c_1^* + B = S^*,
\]
so $\sum_{v \in V} \pi^*(v) = c_1^* + c_2^* + S^* + a^* = 1$ immediately from the definition of $a^*$. We now verify $(\PR(D_k, \alpha)\,\pi^*)_w = \pi^*(w)$ for every $w \in V$. Since $\sum_v \pi^*(v) = 1$,~\eqref{eq:pr-matrix} gives
\[
  (\PR(D_k, \alpha)\,\pi^*)_w = \beta + \sum_{(u, w) \in E(D_k)} \frac{\alpha}{d^+(u)}\,\pi^*(u).
\]
Observe the four algebraic identities
\begin{align}
  \Delta c_1^* &= \beta + r B, &
  (1 + \alpha)c_2^* &= c_1^*, &
  (1 - r)v &= \beta, &
  (1 - r)A &= r(1 - r^k). \label{eq:four-ids}
\end{align}
Using $\Delta c_1^* = c_2^* - r(1 + A)c_1^* = c_1^* - \alpha c_2^* - r(1 + A)c_1^*$ together with $S^* = A c_1^* + B$, the first two identities of~\eqref{eq:four-ids} yield
\begin{equation}\label{eq:c1-bal}
  c_1^* = \beta + r(c_1^* + S^*) + \alpha c_2^*,
\end{equation}
which is precisely the stationary equation at $w = c_1$ (whose in-neighbors are $c_1, b_1, \dots, b_k$ of out-degree $3$ and $c_2$ of out-degree $1$). Subtracting $\alpha c_2^*$ from~\eqref{eq:c1-bal} and using $c_1^* - \alpha c_2^* = c_2^*$ yields
\[
  c_2^* = \beta + r(c_1^* + S^*),
\]
which is the stationary equation at $w = c_2$ (whose in-neighbors are $c_1, b_1, \dots, b_k$, all of out-degree $3$). For each $i \in \{1, \dots, k\}$, the unique in-neighbor of $b_i$ is $b_{i-1}$ (with $b_0 = c_1$), of out-degree $3$; using $(1 - r)v = \beta$,
\[
  \beta + r b_{i-1}^* = (1 - r)v + r\bigl((c_1^* - v)r^{i-1} + v\bigr) = (c_1^* - v)r^i + v = b_i^*.
\]
Finally, since $\PR(D_k, \alpha)$ is column-stochastic, the sum of all $k + 3$ entries of $\PR(D_k, \alpha)\,\pi^*$ equals $\sum_v \pi^*(v) = 1$, and we have already verified $(\PR(D_k, \alpha)\,\pi^*)_w = \pi^*(w)$ for all $w \ne a$; hence $(\PR(D_k, \alpha)\,\pi^*)_a = \pi^*(a)$ automatically (equivalently, summing the chain recurrence gives $(1 - r)S^* = k\beta + r(c_1^* - b_k^*)$, and combining with $(k+3)\beta = 1 - \alpha$ and~\eqref{eq:c1-bal} yields $a^* = \beta + \alpha a^* + r b_k^*$). Therefore $\pi^* = \pi_\alpha(D_k)$. Equation~\eqref{eq:QD} follows by expanding $(b_i^*)^2 = (c_1^* - v)^2 r^{2i} + 2(c_1^* - v) v r^i + v^2$ and summing over $1 \le i \le k$, and~\eqref{eq:FD} follows from $\pi_1(D_k) = e_a$.
\end{proof}

\section{Asymptotic limit \texorpdfstring{$43/32$}{43/32}}\label{sec:limit}

We now prove Theorem~\ref{thm:main}(b).

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Set $\alpha_k := 1 - 1/k$ for $k \ge 1$, so $\alpha_k \in [0, 1)$, $\alpha_k \to 1$, $r_k := \alpha_k / 3 \to 1/3$, and $1 - r_k \to 2/3$. Since $0 \le r_k \le 1/3$, we have $r_k^k \to 0$, $k r_k^k \to 0$, and $r_k^{2k} \to 0$ as $k \to \infty$. Consequently,
\[
  A_k = \frac{r_k(1 - r_k^k)}{1 - r_k} \longrightarrow \frac{1/3}{2/3} = \frac{1}{2}.
\]
Because $\beta_k = \frac{1/k}{k + 3}$, we have $k \beta_k = \frac{1}{k + 3} \to 0$ and $k^2 \beta_k = \frac{k}{k + 3} \to 1$, whence $v_k = \beta_k/(1 - r_k) \to 0$, $k^2 v_k \to 3/2$, and
\[
  k B_k = k v_k (k - A_k) = k^2 v_k - \frac{1}{k}\,(k^2 v_k)\,A_k \longrightarrow \frac{3}{2}.
\]
To evaluate $c_1^*(k) = (\beta_k + r_k B_k)/\Delta_k$, multiply numerator and denominator by $k$ and define $E_k := k \Delta_k$. Substituting $1 + \alpha_k = 2 - 1/k$, $1 - r_k = (2 + 1/k)/3$, and $r_k = (1 - 1/k)/3$ into $\Delta_k = \frac{1}{1 + \alpha_k} - r_k - \frac{r_k^2(1 - r_k^k)}{1 - r_k}$ gives the exact algebraic identity
\begin{align*}
  E_k = k\Delta_k
  &= k\left(\frac{1}{2 - 1/k} - \frac{1 - 1/k}{3} - \frac{(1 - 1/k)^2}{3(2 + 1/k)}\right) + k r_k^k\,\frac{r_k^2}{1 - r_k} \\
  &= \frac{4 - 1/k}{(2 - 1/k)(2 + 1/k)} + k r_k^k\,\frac{r_k^2}{1 - r_k}.
\end{align*}
(Indeed, multiplying $k$ inside and placing the first term over the common denominator $3(2k - 1)(2k + 1)$ yields the numerator $3k^2(2k+1) - (k-1)(2k-1)(2k+1) - (k-1)^2(2k-1) = 12k^2 - 3k = 3k(4k - 1)$.) Letting $k \to \infty$ gives $E_k \to 4/4 + 0 = 1$, and therefore
\[
  c_1^*(k) = \frac{k\beta_k + r_k(k B_k)}{E_k} \longrightarrow \frac{0 + \frac{1}{3} \cdot \frac{3}{2}}{1} = \frac{1}{2},
  \qquad
  c_2^*(k) = \frac{c_1^*(k)}{1 + \alpha_k} \longrightarrow \frac{1/2}{2} = \frac{1}{4}.
\]
Furthermore, $S^*(k) = A_k c_1^*(k) + \frac{1}{k}(k B_k) \to \frac{1}{2} \cdot \frac{1}{2} + 0 = \frac{1}{4}$, so
\[
  a^*(k) = 1 - c_1^*(k) - c_2^*(k) - S^*(k) \longrightarrow 1 - \frac{1}{2} - \frac{1}{4} - \frac{1}{4} = 0.
\]
Finally, in~\eqref{eq:QD}, $2(c_1^* - v_k) v_k A_k \to 0$ and $k v_k^2 = \frac{1}{k}(k^2 v_k) v_k \to 0$, leaving
\[
  Q_D(k, \alpha_k) \longrightarrow \left(\frac{1}{2}\right)^2 \frac{1/9}{1 - 1/9} = \frac{1}{4} \cdot \frac{1}{8} = \frac{1}{32}.
\]
Substituting these four limits into~\eqref{eq:FD} yields
\[
  \lim_{k \to \infty} F_D(k, 1 - 1/k) = \left(\frac{1}{2}\right)^2 + \left(\frac{1}{4}\right)^2 + \frac{1}{32} + 1^2 = \frac{1}{4} + \frac{1}{16} + \frac{1}{32} + 1 = \frac{43}{32}. \qedhere
\]
\end{proof}

\section{Explicit finite counterexamples and exact rational comparison}\label{sec:finite}

We first prove Theorem~\ref{thm:main}(c) by a short elementary interval estimate that avoids expanding any $2000$th power.

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
Set $k = 2000$ ($n = 2003$) and $\alpha = 1999/2000$. Then
\[
  r = \frac{1999}{6000}, \qquad
  \beta = \frac{1}{4\,006\,000}, \qquad
  1 - r = \frac{4001}{6000}, \qquad
  v = \frac{\beta}{1 - r} = \frac{3}{8\,014\,003}.
\]
Write $t := r^{2000}$ and $s := (r^2)^{2000}$. Since $0 \le r^2 \le r \le 1/3$ and $2000 \ge 20$, we have
\[
  0 \le s \le t \le \left(\frac{1}{3}\right)^{20} = \frac{1}{3\,486\,784\,401} < 10^{-9}.
\]
From~\eqref{eq:defs-aux},
\[
  A = \frac{1999}{4001}(1 - t) \in \bigl[0.49962,\, 0.49963\bigr], \qquad
  B = \frac{3}{8\,014\,003}(2000 - A) \ge 0.0007485,
\]
and
\[
  \Delta = \frac{2000}{3999} - \frac{1999}{6000}(1 + A) \in \bigl(0,\, 0.000499938\bigr],
\]
using $A \ge \frac{1999}{4001}(1 - 10^{-9})$ directly, which gives $\Delta \le \frac{2000}{3999} - \frac{1999}{6000}\bigl(1 + \frac{1999}{4001}(1 - 10^{-9})\bigr) = 0.00049993769\ldots < 0.000499938$. Consequently,
\begin{align*}
  c_1^* &= \frac{\beta + r B}{\Delta} \ge \frac{1/4\,006\,000 + (1999/6000)(0.0007485)}{0.000499938} = 0.4993116\ldots \ge 0.49931, \\
  c_2^* &= \frac{2000}{3999}\,c_1^* \ge 0.249717\ldots \ge 0.24971, \\
  1 - a^* &= c_1^* + c_2^* + A c_1^* + B \ge 0.49931 + 0.24971 + (0.49962)(0.49931) + 0.0007485 \\
  &= 0.999233\ldots \ge 0.9992.
\end{align*}
For the chain sum~\eqref{eq:QD}, note that $c_1^* - v \ge 0.49931 - 3/8\,014\,003 > 0.4993$, the middle and last terms are nonnegative, and
\[
  \frac{r^2}{1 - r^2}(1 - s) = \frac{3\,996\,001}{32\,003\,999}(1 - s) \ge 0.1248,
\]
so $Q_D(2000, 1999/2000) \ge (0.4993)^2 \cdot 0.1248 = 0.031112\ldots \ge 0.0311$. Substituting these four lower bounds into~\eqref{eq:FD} yields
\[
  F_D(2000, 1999/2000) \ge 0.49931^2 + 0.24971^2 + 0.0311 + 0.9992^2 = 1.3411662002 > 1.34 = \frac{67}{50}.
\]
Taking square roots gives~\eqref{eq:k2000}, contradicting Conjecture~2.2 of~\cite{farnan2021}.
\end{proof}

\paragraph{Exact rational threshold and comparison with $\Gamma(k)$.}
As an independent computational check (not used in the proofs above or in Lean), we evaluated the closed forms of $D_k$ and $\Gamma(k)$ in exact Python \texttt{fractions.Fraction} arithmetic and verified the closed form of $D_k$ against full $n \times n$ exact Gauss--Jordan elimination of $(\PR(D_k, \alpha) - I)\pi = 0$ for $k \in \{2, 3, 4, 5, 6, 10\}$ (and of $\Gamma(10)$), confirming exact entrywise equality and unique $\pi_1 = e_a$ in every case. Along $\alpha_2 = 1 - 1/k$, scanning $2 \le k \le 1302$ shows that $F_D(k, 1 - 1/k)$ increases strictly with $k$ and first exceeds $67/50$ at $k = 1302$ ($n = 1305$ vertices):
\begin{align*}
  F_D(1301, 1300/1301) &= 1.339998499\ldots < \frac{67}{50} \qquad (\text{gap } {-1.501 \times 10^{-6}}), \\
  F_D(1302, 1301/1302) &= 1.340001370\ldots > \frac{67}{50} \qquad (\text{gap } {+1.370 \times 10^{-6}}).
\end{align*}
Choosing $\alpha_2$ closer to $1$ lowers the required graph size slightly: for $\alpha_2 = 1 - 10^{-6}$, $F_D(1071, 1 - 10^{-6}) = 1.339998269\ldots < 67/50$ while $F_D(1072, 1 - 10^{-6}) = 1.340001755\ldots > 67/50$ ($n = 1075$ vertices). Table~\ref{tab:compare} compares $D_k$ against $\Gamma(k)$ along $\alpha_2 = 1 - 1/k$.

\begin{table}[htbp]
\centering
\caption{Exact rational squared $\ell_2$-distances $F_D(k) := \normtwo{\pi_1(D_k) - \pi_{1 - 1/k}(D_k)}^2$ and $F_\Gamma(k) := \normtwo{\pi_1(\Gamma(k)) - \pi_{1 - 1/k}(\Gamma(k))}^2$, displayed to nine decimal places ($\sqrt{67/50} \approx 1.157583690$, $\sqrt{43/32} \approx 1.159202312$).}
\label{tab:compare}
{\small
\begin{tabular}{@{}rrcccc@{}}
\toprule
$k$ & $n$ & $F_D(k)$ & $F_D(k) - 67/50$ & $F_\Gamma(k)$ & $F_\Gamma(k) - 67/50$ \\
\midrule
$10$ & $13$ & $1.018128659$ & $-3.219 \times 10^{-1}$ & $1.014996835$ & $-3.250 \times 10^{-1}$ \\
$100$ & $103$ & $1.296990743$ & $-4.301 \times 10^{-2}$ & $1.293397052$ & $-4.660 \times 10^{-2}$ \\
$500$ & $503$ & $1.334044967$ & $-5.955 \times 10^{-3}$ & $1.330329084$ & $-9.671 \times 10^{-3}$ \\
$1000$ & $1003$ & $1.338874615$ & $-1.125 \times 10^{-3}$ & $1.335141861$ & $-4.858 \times 10^{-3}$ \\
$1302$ & $1305$ & $1.340001370$ & $+1.370 \times 10^{-6}$ & $1.336264650$ & $-3.735 \times 10^{-3}$ \\
$2000$ & $2003$ & $1.341306556$ & $+1.307 \times 10^{-3}$ & $1.337565227$ & $-2.435 \times 10^{-3}$ \\
$5000$ & $5003$ & $1.342771238$ & $+2.771 \times 10^{-3}$ & $1.339024717$ & $-9.753 \times 10^{-4}$ \\
$\infty$ & --- & $1.343750000$ & $+3.750 \times 10^{-3}$ & $1.340000000$ & $0$ \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Lean 4 formalization}\label{sec:lean}

\begin{sloppypar}
All proofs in Sections~\ref{sec:exact}--\ref{sec:finite} are formalized in Lean~4 with Mathlib~\cite{mathlib2020} (v4.36.0) across two self-contained modules, {\small\nolinkurl{Proofs/FarnanKenterDefs.lean}} (627 lines) and {\small\nolinkurl{Proofs/FarnanKenter.lean}} (739 lines), verified by {\small\nolinkurl{Proofs/Check/FarnanKenter.lean}} (37 lines) at \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit {\small\texttt{aee4dae5e780af599ffb35ce3640c6f0eb7890e2}}. The definitions of {\small\nolinkurl{IsProbDist}}, {\small\nolinkurl{IsStochasticMatrix}}, {\small\nolinkurl{IsStationaryMeasure}}, {\small\nolinkurl{Matrix.IsUnichain}}, {\small\nolinkurl{pageRankMatrix}}, {\small\nolinkurl{IsPageRankVector}}, {\small\nolinkurl{pageRankVector}}, {\small\nolinkurl{IsPageRankConvergent}}, and {\small\nolinkurl{FarnanKenterConjecture}} reproduce the corresponding definitions in Google DeepMind's \texttt{formal-papers-2021}~\cite{fp2021} (and its {\small\nolinkurl{PaperLib}} modules, in particular {\small\nolinkurl{Unichain.lean}}) verbatim, with {\small\nolinkurl{outDegree D v}} defined identically as the cardinality of out-neighbors of $v$ and {\small\nolinkurl{DVertex k}} defined as an abbreviation for {\small\nolinkurl{Fin (k + 3)}}.
\end{sloppypar}

Table~\ref{tab:lean} lists the nine top-level theorems checked in {\small\nolinkurl{Proofs/Check/FarnanKenter.lean}}. All nine compile cleanly and depend only on the standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}, with no \lean{sorry} and no \lean{native\_decide}. The Python rational threshold scan ($k = 1302$ and $k = 1072$) and comparison in Table~\ref{tab:compare} are not formalized in Lean.

\begin{table}[htbp]
\centering
\caption{Main declarations in namespace \lean{FarnanKenter} checked in {\small\nolinkurl{Proofs/Check/FarnanKenter.lean}}.}
\label{tab:lean}
{\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Existence of unichain PageRank vector & \lean{isPageRankVector\_pageRankVector} \\
Uniqueness of unichain PageRank vector & \lean{eq\_pageRankVector\_of\_isPageRankVector} \\
Proposition~\ref{prop:alpha1} (convergence of $(D_k, 1)$) & \lean{isPageRankConvergent\_digraphD\_one} \\
Proposition~\ref{prop:alpha1} ($\pi_1(D_k) = e_a$) & \lean{pageRankVector\_digraphD\_one} \\
Proposition~\ref{prop:closed} (convergence for $0 \le \alpha < 1$) & \lean{isPageRankConvergent\_digraphD\_of\_lt\_one} \\
Proposition~\ref{prop:closed} (closed-form $\pi_\alpha(D_k) = \mathrm{solD}\,k\,\alpha$) & \lean{pageRankVector\_digraphD\_eq} \\
Theorem~\ref{thm:main}(b) ($\lim_{k \to \infty} \normtwo{\pi_1 - \pi_{1 - 1/k}}^2 = 43/32$) & \lean{tendsto\_digraphD\_l2\_norm\_sq} \\
Theorem~\ref{thm:main}(c) (explicit counterexample at $k = 2000$) & \lean{exists\_explicit\_counterexample\_k2000} \\
Theorem~\ref{thm:main}(c) (disproof $\neg$\,\lean{FarnanKenterConjecture}) & \lean{not\_farnanKenterConjecture} \\
\bottomrule
\end{tabular}
}
\end{table}

\section*{Acknowledgments}
This note and its Lean~4 formalization were generated primarily with AI systems (Claude, Gemini, and other AI models) under the supervision of Yufeng Liu, who assumes responsibility for verification and release; no human author is claimed.


{\small
\begin{thebibliography}{10}

\bibitem{aksoy2016extreme}
S.~Aksoy, F.~Chung, and X.~Peng,
\emph{Extreme values of the stationary distribution of random walks on directed graphs},
Adv.\ Appl.\ Math.\ \textbf{81} (2016), 128--155,
\nolinkurl{doi:10.1016/j.aam.2016.06.012};
preprint \nolinkurl{arXiv:1602.01162}.

\bibitem{boldi2005}
P.~Boldi, M.~Santini, and S.~Vigna,
\emph{PageRank as a function of the damping factor},
in \emph{Proceedings of the 14th International Conference on World Wide Web (WWW '05)},
ACM, 2005, pp.\ 557--566,
\nolinkurl{doi:10.1145/1060745.1060827}.

\bibitem{boldi2009}
P.~Boldi, M.~Santini, and S.~Vigna,
\emph{PageRank: Functional dependencies},
ACM Trans.\ Inf.\ Syst.\ \textbf{27}(4) (2009), Art.\ 19, 1--23,
\nolinkurl{doi:10.1145/1629096.1629097}.

\bibitem{pagerank}
S.~Brin and L.~Page,
\emph{The anatomy of a large-scale hypertextual Web search engine},
Comput.\ Networks ISDN Syst.\ \textbf{30}(1--7) (1998), 107--117,
\nolinkurl{doi:10.1016/S0169-7552(98)00110-X}.

\bibitem{farnan2021}
J.~Farnan and F.~H.~J.~Kenter,
\emph{A Tale of Two Limits: An Extremal Pagerank Problem},
preprint \nolinkurl{arXiv:2104.07727v1}, 2021,
\nolinkurl{doi:10.48550/arXiv.2104.07727}.

\bibitem{gleich2015}
D.~F.~Gleich,
\emph{PageRank Beyond the Web},
SIAM Rev.\ \textbf{57}(3) (2015), 321--363,
\nolinkurl{doi:10.1137/140976649};
preprint \nolinkurl{arXiv:1407.5107}.

\bibitem{fp2021}
Google DeepMind,
\emph{formal-papers-2021}, formalization of \nolinkurl{arXiv:2104.07727} (modules \nolinkurl{PageRank.lean}, \nolinkurl{LadderGraph.lean}, and \nolinkurl{GeneralConstruction.lean}),
\nolinkurl{https://github.com/google-deepmind/formal-papers-2021}, commit \nolinkurl{44d59df0aa60}, December~2026
(with \nolinkurl{PaperLib/Probability/MarkovChain/Unichain.lean} in \nolinkurl{https://github.com/google-deepmind/formal-papers}, commit \nolinkurl{73c76b4ba558}).

\bibitem{hornandjohnson}
R.~A.~Horn and C.~R.~Johnson,
\emph{Matrix Analysis}, 2nd ed.,
Cambridge University Press, 2012,
\nolinkurl{doi:10.1017/CBO9781139020411}.

\bibitem{langville2011google}
A.~N.~Langville and C.~D.~Meyer,
\emph{Google's PageRank and Beyond: The Science of Search Engine Rankings},
Princeton University Press, 2011,
\nolinkurl{doi:10.2307/j.ctt7t8z9}.

\bibitem{mathlib2020}
The mathlib Community,
\emph{The Lean mathematical library},
in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)},
ACM, 2020, pp.\ 367--381,
\nolinkurl{doi:10.1145/3372885.3373824}.

\bibitem{son2012}
S.-W.~Son, C.~Christensen, P.~Grassberger, and M.~Paczuski,
\emph{PageRank and rank-reversal dependence on the damping factor},
Phys.\ Rev.\ E \textbf{86}(6) (2012), 066104,
\nolinkurl{doi:10.1103/PhysRevE.86.066104};
preprint \nolinkurl{arXiv:1201.4787}.

\end{thebibliography}
}
\end{document}